\documentclass[11pt]{article}
\usepackage[T1]{fontenc}
\usepackage{lmodern,microtype}
\usepackage[margin=1in]{geometry}
\usepackage{amsmath,amssymb,amsthm,mathtools}
\usepackage{booktabs,tikz}
\usetikzlibrary{arrows.meta}
\usepackage[colorlinks,linkcolor=blue!46!black,citecolor=blue!46!black,urlcolor=blue!46!black]{hyperref}
\hypersetup{pdftitle={Sharp link-dimension thresholds for coherent routing of quantum erasure codes}}
\allowdisplaybreaks[1]

\newtheorem{theorem}{Theorem}[section]
\newtheorem{proposition}[theorem]{Proposition}
\newtheorem{lemma}[theorem]{Lemma}

\theoremstyle{definition}
\newtheorem{problem}[theorem]{Open problem}

\newcommand{\FF}{\mathbb F}
\newcommand{\CC}{\mathbb C}
\newcommand{\RR}{\mathbb R}
\newcommand{\id}{\mathrm I}
\newcommand{\SR}{\operatorname{SR}}
\newcommand{\rank}{\operatorname{rank}}
\newcommand{\ran}{\operatorname{ran}}

\newcommand{\tr}{\operatorname{tr}}
\newcommand{\Pm}{\mathcal P}

\newcommand{\ip}[2]{\langle #1,#2\rangle}
\newcommand{\rtplus}{AB\mid CD}
\newcommand{\rtminus}{AD\mid BC}

\title{Sharp link-dimension thresholds for\\ coherent routing of quantum erasure codes}
\IfFileExists{author.tex}{\author{Xiarui Zhan}
\hypersetup{pdfauthor={Xiarui Zhan}}
}{\author{}}
\date{15 December 2026}

\begin{document}
\maketitle

\begin{abstract}
We consider a four-party entanglement source with two coherently controlled routes. Each route can act jointly within a pair of groups and has a limited Schmidt dimension across its own cut. For a linear-code absolutely maximally entangled state of local dimension \(d=q^n\), the region of asymptotic link-dimension exponents \(a_+,a_-\) is exactly \(a_+^2+a_-^2\ge4\). The same threshold holds for exact heralded preparation and for any fixed positive conditional fidelity, with arbitrary complex amplitudes and subsequent local operations and classical communication. A midpoint inequality in the CAT(0) tensor spectrum gives achievability for every fixed four-party tensor. A Gaussian cut price and a boundary-sweep estimate give the fidelity converse for the code states. Heralding separately obeys \(pF\le R/d^2\). We compute the optimum at several finite or larger-budget points, including \(F=1,\ p=1/8\) with \(d=16\) and Schmidt dimension \(R=32\) on each route. We also give two-setting fidelity tests and extend the routing construction to erasure codes with several senders. The optimal heralding exponent at the symmetric critical budget \(R=d^{\sqrt2+o(1)}\) remains open.
\end{abstract}

\section{Routing model and results}

Fix four stations \(A,B,C,D\) and two cuts \(\mathcal C_+=\rtplus\) and \(\mathcal C_-=\rtminus\). A route state \(\psi_i\) has unit norm and \(\SR_{\mathcal C_i}(\psi_i)\le R_i\), where \(\SR_{\mathcal C_i}\) is the matrix rank of the corresponding flattening. Joint operations inside the two groups of a route are available. One ideal link of dimension \(R_i\) connecting its groups can prepare any such state from its Schmidt decomposition. The control is prepared together with the stations in \(\sum_i\sqrt{q_i}\lvert i\rangle\psi_i\), where \(\sum_i q_i=1\). We accept a single specified path outcome, the normalized rank-one projection onto \(h\), followed by local operations and classical communication (LOCC) among the individual stations. We include the path projection and any subsequent filters in the total probability \(p\). The conditional squared fidelity to the normalized target \(Y\) is \(F=\langle Y|\rho_{\mathrm{succ}}|Y\rangle\). The link budget counts the dimension within each controlled route. Coherent control of the route and the operations within groups are resources of the model.

Our target is the four-party absolutely maximally entangled (AME) state
\begin{equation}
 Y_C=\frac{1}{q}\sum_{a,b\in\FF_q}
       |a,b,a+b,a+\lambda b\rangle,\qquad \lambda\in\FF_q\setminus\{0,1\},
 \label{eq:ame}
\end{equation}
and its stationwise tensor powers \(Y=Y_C^{\otimes n}\), with \(d=q^n\). The alphabet can be any prime-power field of size \(q\ge3\). The proof also applies to an additive code in \(G^4\) for a finite abelian group \(G\) of order \(q\), provided any two coordinates determine the codeword and range freely. Every two-station marginal is \(\id/d^2\). With one station used as a Choi reference, the three remaining stations encode a \(d\)-level logical input and correct any one erased share \cite{cleve,helwig}.

\begin{theorem}[Exact and fixed-fidelity link exponents]\label{thm:circle}
For the target \(Y_C^{\otimes n}\), the set of \((a_+,a_-)\) achievable with \(R_i\le d^{a_i+o(1)}\) and any prescribed \(F\ge F_0\in(0,1]\) is
\begin{equation}
 a_+,a_-\ge0,\qquad a_+^2+a_-^2\ge4.
 \label{eq:circle}
\end{equation}
Every point is achievable with \(F=1\) and positive heralding probability for each \(n\). The achievability statement holds for the powers of any fixed nonzero four-party tensor of local dimension \(q\), taken as normalized states. For the code targets, if \(a=\log_d\max_i R_i\le\sqrt2\), then
\begin{equation}
 F\le \min\!\left\{1,\,
 2d^{-\left[\sqrt2-(a+\sqrt{4-a^2})/2\right]}\right\}.
 \label{eq:finite-f}
\end{equation}
\end{theorem}

One route by itself needs a \(d^2\)-dimensional link for exact preparation. The two-route threshold is \(d^{\sqrt2+o(1)}\) per link. Every fixed distance inside the excluded region forces \(F\) to vanish as a power of \(d\), even on successful samples. In contrast, any single cut tested in isolation has an AME Schmidt spectrum that some rank-one route state can reproduce. For a balanced cut one uses a product of two \(d\)-dimensional Bell pairs placed inside the groups of an allowed route that crosses that test cut. A Bell pair incident on the tested station reproduces its single-station spectrum. The obstruction in Theorem~\ref{thm:circle} uses one tensor-spectral quantity on the coherent sum.

The exponent \(\sqrt2\) for two crossed Bell pairs is part of the shifted crossing theorem of OpenAI \cite{geo,khoruzhii}. Related work gives the Euclidean spectral price of stabilizer states and a five-party separation from independent cut tests \cite{diao}. Theorem~\ref{thm:circle} extends the circular achievability region to all fixed four-party targets and matches it with a fidelity converse for a perfect four-party erasure resource. The heralding, noise and finite-dimensional results below use the same operational model throughout.

\begin{figure}[t]
\centering
\begin{tikzpicture}[x=1cm,y=1cm,>=Stealth,font=\small]
  \definecolor{routeblue}{RGB}{29,87,148}
  \definecolor{routered}{RGB}{170,53,48}
  \draw[black!35] (0,0) -- (1.35,1.35) -- (0,2.7)
    -- (-1.35,1.35) -- cycle;
  \draw[black!28,dashed] (0,0) -- (0,2.7) (-1.35,1.35) -- (1.35,1.35);
  \draw[->,thick,routeblue] (0,1.35) -- (0.91,2.26)
    node[above right,inner sep=1pt] {\(u+v\)};
  \draw[->,thick,routered] (0,1.35) -- (0.91,0.44)
    node[below right,inner sep=1pt] {\(u-v\)};
  \fill (1.35,1.35) circle (1.6pt) node[right] {\(A\)};
  \fill (0,2.7) circle (1.6pt) node[above] {\(B\)};
  \fill (-1.35,1.35) circle (1.6pt) node[left] {\(C\)};
  \fill (0,0) circle (1.6pt) node[below] {\(D\)};
  \fill (0,1.35) circle (1.4pt) node[below left,inner sep=2pt] {\(O\)};
  \node[below=5mm] at (0,0) {(a) Euclidean witness};
  \begin{scope}[shift={(3.8,0)},x=1.33cm,y=1.33cm]
    \fill[routeblue!12] (2,0) arc (0:90:2) -- (0,2.10)
      -- (2.10,2.10) -- (2.10,0) -- cycle;
    \draw[->] (-0.06,0) -- (2.23,0) node[right,inner sep=1pt] {\(a_+\)};
    \draw[->] (0,-0.06) -- (0,2.23) node[above,inner sep=1pt] {\(a_-\)};
    \draw[thick,routeblue] (2,0) arc (0:90:2);
    \draw[black!35,dashed] (0,0) -- (2.05,2.05);
    \node[below left] at (0,0) {\(0\)};
    \node[below] at (2,0) {\(2\)};
    \node[left] at (0,2) {\(2\)};
    \fill (1.4142,1.4142) circle (1.55pt)
      node[above right,align=left,inner sep=1.4pt] {\((\sqrt2,\sqrt2)\)};
    \node[below=5mm] at (1.0,0) {(b) Achievable exponents};
  \end{scope}
\end{tikzpicture}
\caption{At the symmetric witnessing placement, the station vectors are \(u,v,-u,-v\) with \(u\perp v\). The group-center displacements follow \(u+v\) and \(u-v\) for the two cuts. The squared lengths always sum to four for unit \(u,v\), giving the circular resource boundary. The region above the arc is achievable.}
\label{fig:geometry}
\end{figure}

\section{Euclidean geometry of the threshold}
\label{sec:geometry}

We use ordinary tensor-spectral prices in base-two logarithms \cite{strassen,geo,arith}. A wire of dimension \(r\) joining sites at distance \(\ell\) has price \(\ell\log_2 r\). Prices add on tensor products and decrease under local linear maps and contractions at a site. Temporarily introducing sites and wires provides upper bounds on the resulting tensor. Given a fixed placement in \(\RR^2\), let \(\Pm(X)\) be the supremum of \(H(X)\) over compatible Euclidean spectral systems on that flat. A sum of \(J\) tensors has price at most the maximum summand price plus \(\Delta\log_2 J\), where
\[
 \Delta=\sqrt{2\pi}\,\mathbb E\max_{V\in\{A,B,C,D\}}g\cdot x_V,\qquad
 g\sim N(0,\id_2).
\]
The formula is the price of a common binary label, multiplied by \(\log_2 J\). In the plane \(\Delta\) is half the perimeter of the convex hull, with its continuous value for degenerate configurations. We distinguish a fixed Euclidean spectral system from a general ordinary spectral point, whose two-terminal wire distances admit a complete CAT(0) extension \cite[\emph{Curvature}]{geo}. The former provides our converse witnesses. The latter extension allows an upper bound valid at all ordinary spectral points in the achievability argument.

\subsection{Achievability from a quadrilateral midpoint}

Take an arbitrary ordinary spectral point and extend its wire distances to a CAT(0) space. Write \(XY\) for the distance of two sites. Let \(M_1\) and \(M_2\) be the midpoints of \(AC\) and \(BD\), and let \(O\) be the midpoint of \(M_1M_2\). Applying the CAT(0) midpoint inequality first to \(O\) and then to \(M_1,M_2\) gives
\begin{equation}
 \sum_{V\in\{A,B,C,D\}} OV^2
 \le \tfrac12(AB^2+BC^2+CD^2+DA^2)-M_1M_2^2 .
 \label{eq:midpoint}
\end{equation}
In the second application the two diagonal terms cancel the exact sums \(M_1A^2+M_1C^2=AC^2/2\) and \(M_2B^2+M_2D^2=BD^2/2\). Let \(\ell_+=\max(AD,BC)\) and \(\ell_-=\max(AB,CD)\). A star centered at \(O\), whose four legs have dimension \(q\), prepares an arbitrary tensor \(T\). By Cauchy--Schwarz its price satisfies
\begin{equation}
 H(T)\le 2(\log_2 q)\sqrt{\ell_+^2+\ell_-^2}.
 \label{eq:universal-star}
\end{equation}

To turn this into a restricted sum, fix \(a_i>0\) with \(A_0=\sqrt{a_+^2+a_-^2}>2\). Choose \(\tau\in(2A_0,A_0^2)\). For a sufficiently large block length \(m\), form the four-way direct sum \(B_m\) of one wire on each perimeter edge. The bit length on an edge crossing route \(i\) is \(b_i=\lfloor m(\log_2 q)\tau/a_i\rfloor\). Each of the four edges crosses just one of the two routes. For \(L=\max_i\ell_i/a_i>0\), eq.~\eqref{eq:universal-star} gives
\[
 H(T^{\otimes m})\le 2m(\log_2 q) A_0 L
 <\max_i b_i\ell_i\le H(B_m).
\]
If \(L=0\), all endpoints have zero distance, so \(T^{\otimes m}\) has spectral value 1 and \(B_m\) has spectral value 4. Strict spectral comparison \cite[\emph{Strict spectral comparison}]{geo} yields a constant \(K\) with \(T^{\otimes mk}\) a local linear restriction of \(K\) copies of \(B_m^{\otimes k}\) in direct sum for every \(k\).

Expanding this direct sum gives at most \(K4^k\) terms. Let \(v_i\) be the total bits of wires crossing cut \(i\) in one term. They obey \(a_+v_++a_-v_-\le mk(\log_2 q)\tau\). Since \(\tau<a_+^2+a_-^2\), at least one cut has \(v_i\le a_i mk\log_2 q\). Assign the term to its corresponding route. Summing the assigned terms adds at most \(\log_2 K+2k\) to the log-rank budget of each route. For a point strictly outside the circle we start with slightly smaller exponents and take \(m\) large enough to absorb this cost. The residual copies when \(n\) is not a multiple of \(m\) add a bounded cost. A diagonal choice of decreasing slack reaches the boundary with \(o(n)\) overhead. The endpoints \((2,0),(0,2)\) use a single route. Equation~\eqref{eq:l1} below turns every such finite decomposition into an exact conditional preparation.

\subsection{Converse from two orthogonal loads}

Use the Euclidean positions \(x_A=u,\ x_B=v,\ x_C=-u,\ x_D=-v\) for nonparallel unit \(u,v\). For a generic Gaussian direction the four projected locations have ordering with one member of each opposite pair in the first two positions. The successive nontrivial cuts have log-ranks \(\log_2 d,\ 2\log_2 d,\ \log_2 d\). The Gaussian cut formula \cite[Appendix A]{arith} therefore gives \(w_C=4\log_2 d\), the price of two opposite Bell wires at these placements. The width is \(\Delta=\|u+v\|+\|u-v\|\).

Represent route \(i\) by two group centers, joined by an \(R_i\)-dimensional wire. Put the centers at distance \(\ell\ge0\) from the origin on opposite sides of the unit vector along \(u+v\) for \(i=+\) or \(u-v\) for \(i=-\). Four output wires of dimension \(d\) connect the centers to their respective stations. Writing \(s_\pm=\|u\pm v\|\), their total price in units of \(\log_2 d\) is bounded by
\begin{equation}
 L_i(\ell)=4\sqrt{1-s_i\ell+\ell^2}+2\ell\log_d R_i .
 \label{eq:route-euclidean-cost}
\end{equation}
Further product maps at the stations preserve this upper bound. The derivative at the common center is \(L'_i(0)=2(\log_d R_i-s_i)\). The two loads satisfy \(s_+^2+s_-^2=4\) and their lengths can range over the positive quadrant of this circle. Inside \eqref{eq:circle} one can therefore choose both \(s_i>a_i\). Both route prices then fall below \(4\log_2 d\) by a fixed fraction of \(\log_2 d\).

The following fidelity bound supplies the converse for complex amplitudes. Its proof in Appendix~\ref{app:flux} adapts the boundary-flux argument for independent shared labels in \cite{arith} to the four-coordinate code.
\begin{lemma}[Code overlap and price]\label{lem:code-overlap}
At the placement above, any nonzero four-party tensor \(X\) of squared overlap \(F_X=|\langle Y,X\rangle|^2/\|X\|_2^2>0\) obeys
\begin{equation}
 \Pm(X)+\Delta\log_2(1/F_X)\ \ge\ 4\log_2 d .
 \label{eq:code-overlap}
\end{equation}
\end{lemma}

Each successful LOCC record is a product Kraus operator applied to the two-route sum. Its \(\Pm\) is bounded by the larger of the two route prices plus \(\Delta\). Lemma~\ref{lem:code-overlap} now gives \(F_X\le 2d^{-c}\) for every fixed exponent point inside the excluded region and some \(c>0\). Fidelity to a pure target is affine in the conditional state, so the bound holds after mixing successful records. For a symmetric budget set \(u\perp v\) and minimize \eqref{eq:route-euclidean-cost} on \(\ell\ge0\). For \(a\le\sqrt2\) the minimum is \(\sqrt2(a+\sqrt{4-a^2})\) and \(\Delta=2\sqrt2\), proving \eqref{eq:finite-f}.

\section{Heralding probability and path visibility}
\label{sec:heralding}

\subsection{A norm variational principle}

Let \(R=\max_i R_i\) and \(s=R/d^2\), with the effective budgets capped at \(d^2\), the full rank of either cut. Refine the successful LOCC operations after the specified path outcome to product Kraus operators \(K_j\) with \(\sum_j K_j^\dagger K_j\preceq\id\), and write \(h_i=\langle h|i\rangle\). For a vector \(Z\) whose rank across \(\mathcal C_i\) is at most \(R_i\), the flat target spectrum gives
\begin{equation}
 |\ip{Y}{Z}|^2\le (R_i/d^2)\|Z\|_2^2.
 \label{eq:flat}
\end{equation}
The product operators preserve the rank bound. By Cauchy--Schwarz in \(i\) and completeness in \(j\),
\begin{equation}
 pF=\sum_j\left|\sum_i h_i\sqrt{q_i}\,\ip{Y}{K_j\psi_i}\right|^2
 \le \frac{q_+R_++q_-R_-}{d^2}\le s .
 \label{eq:pf}
\end{equation}
When the two routes are chosen classically, each successful component separately obeys \eqref{eq:flat}, and \(F\le s\). A normalized Schmidt truncation on one route attains \(p=1,F=s\), so the bound on \(pF\) is sharp for every budget. Constant \(p\) and constant \(F\) together require the exponent 2.

\begin{proposition}[Optimal probability at unit fidelity]\label{prop:norm}
For specified route ranks, let
\begin{equation}
 L_*=\inf\left\{\|X_+\|_2+\|X_-\|_2:
   Y=X_++X_-,\quad \SR_{\mathcal C_i}(X_i)\le R_i\right\}.
 \label{eq:l1}
\end{equation}
The optimal exact probability is \(p_{\max}=L_*^{-2}\), with value zero for an empty feasible set.
\end{proposition}

\begin{proof}
For any decomposition, take \(q_i=\|X_i\|_2/\sum_k\|X_k\|_2\),
\(h_i=\sqrt{q_i}\), and \(\psi_i=X_i/\|X_i\|_2\) for the nonzero terms. The unnormalized output is \(Y/\sum_k\|X_k\|_2\). Conversely, a pure conditional output implies \(\sum_i V_{ij}=\alpha_jY\) in each successful record, where \(V_{ij}=h_i\sqrt{q_i}\,K_j\psi_i\). Thus
\[
 L_*\sqrt p
 \le \left(\sum_j \left(\sum_i\|V_{ij}\|_2\right)^2\right)^{1/2}
 \le \sum_i |h_i|\sqrt{q_i}
           \left(\sum_j\|K_j\psi_i\|_2^2\right)^{1/2}
 \le 1 .
\]
\end{proof}

For a fixed symmetric exponent \(a>\sqrt2\), the exact rank construction gives \(p\ge d^{-C(a,Y_C)}\) for some finite constant. Choose an interior budget exponent \(\widetilde a\in(\sqrt2,a)\) for the construction in Section~\ref{sec:geometry}. Fix a block of \(n_0=mk_0\) copies and keep its \(J\le K4^{k_0}\) restricted perimeter-wire terms \(V_j\) before assigning routes. By choosing \(m\) and then \(k_0\) large, we can make \(\log_q J/n_0<a-\widetilde a\). In the product of \(b\) blocks the wire-bit constraint still holds, so each term has rank at most \(q^{\widetilde a n_0 b}\) on at least one cut. Grouping the \(J^b\) terms by such cuts stays within exponent \(a\). The sum of the two component norms is at most \((\sum_{j=1}^J\|V_j\|_2)^b\). The fewer than \(n_0\) residual copies require only a bounded rank factor, absorbed by the strict slack for all sufficiently large \(n\). Equation~\eqref{eq:l1} gives the claimed probability. The constant depends on the block chosen at fixed positive slack. The critical case is the following separate problem.

\begin{problem}[Critical heralding]\label{prob:critical}
For \(Y=Y_4^{\otimes n}\) and \(d=4^n\), with \(Y_4\) specified below, determine the optimal exact probability exponent at the symmetric budget \(R=d^{\sqrt2+o(1)}\). Equation~\eqref{eq:pf} permits \(p=d^{-(2-\sqrt2)+o(1)}\). Achieving this exponent requires a decomposition in \eqref{eq:l1} with \(L_*\le d^{1-1/\sqrt2+o(1)}\) along such a sequence of budgets.
\end{problem}

\subsection{Exact saturation at finite and logarithmic compression}
\label{sec:saturation}

Define \(Y_4\) on two bits \((x_V,y_V)\) at each station \(V\). In alphabetical order of the neighboring stations assign \(x_V,y_V,x_V+y_V\) to the three incident edges of \(K_4\). Write \(\ell_{VW}\) for the label at the \(V\) end of \(VW\). Then
\begin{equation}
 (Y_4)_{\boldsymbol x,\boldsymbol y}
   =\frac{1}{16}(-1)^{\sum_{VW\in K_4}\ell_{VW}\ell_{WV}} .
 \label{eq:graph-ame}
\end{equation}
At each balanced cut the two crossing labels at every station give independent coordinates. After relabeling and multiplying group-local phases, the flattening is the normalized kernel of four binary Fourier transforms. Thus all 16 Schmidt coefficients are \(1/4\). The two Pauli checks below also give a station-local Clifford identification with \eqref{eq:ame} at \(q=4\).

Let \(N=2^n\), so \(d=N^2\). Starting with a tensor of four \(N\)-dimensional legs, apply normalized Hadamards to the \(C,D\) legs. Read these four legs on the incidence labels of the two diagonals \(AC,BD\), using vector-valued bits in \(\FF_2^n\). Multiply by \(N^{-2}\) and by the phase \((-1)^{\sum \ell_{VW}\cdot\ell_{WV}}\) over the four perimeter edges. This linear map is an isometry because each fixed four-tuple of diagonal incidences has \(N^4\) preimages. It sends \(\Phi_{AC}(N)\Phi_{BD}(N)\) to \(Y_4^{\otimes n}\), with \(\Phi\) the normalized Bell state. In either allowed cut, the diagonal incidence and the one crossing perimeter incidence form a coordinate system at every station. Up to group-local phase multipliers and permutations, the output flattening is the input flattening tensored with two rank-\(N\) Fourier kernels. Each route rank is therefore multiplied by \(N^2\).

For \(m\mid N\), suppose \(J_1,\ldots,J_{m-1}\) are real pairwise anticommuting skew-symmetric orthogonal matrices of order \(N\). Put \(U_0=\id\), \(U_i=J_i\), and define the isometry \(V z=m^{-1/2}\sum_{j=0}^{m-1}|j\rangle\otimes U_jz\) and projection \(P=\id_{N/m}\otimes VV^{\mathsf T}\). The partial transpose \(\Gamma\) on the second \(N\)-dimensional factor transposes each block \(U_iU_j^{\mathsf T}/m\). Diagonal blocks are \(\id_N/m\), and off-diagonal blocks are skew-symmetric. Consequently
\begin{equation}
 P+P^\Gamma=\frac{2}{m}\id_{N^2},\qquad \rank P=N^2/m .
 \label{eq:projection-identity}
\end{equation}
In the \(\rtplus\) flattening, split the Bell product \(\id_{N^2}/N\) as \(mP/(2N)+mP^\Gamma/(2N)\). The second term has the same rank as the first in the \(\rtminus\) flattening, up to a column permutation. Both squared Frobenius norms are \(m/4\), and both overlaps with the target are \(1/2\). Apply the isometry above to the decomposition. The resulting AME protocol has
\begin{equation}
 R_+=R_-=\frac{d^2}{m},\qquad F=1,\qquad p=\frac1m.
 \label{eq:saturation}
\end{equation}
It attains \eqref{eq:pf}. The two path states are normalized versions of the two terms, whose overlap is \(2/m-1\). The \(m\) diagonal blocks carry equal signal weight and the off-diagonal blocks cancel.

For an unbounded family, take \(J=\left(\begin{smallmatrix}0&-1\\1&0\end{smallmatrix}\right)\) and \(Z=\operatorname{diag}(1,-1)\). The matrices \(Z^{\otimes(i-1)}\otimes J\otimes\id_2^{\otimes(n-i)}\), \(1\le i\le n\), satisfy the requirements. The largest power of two \(m\le n+1\) gives saturation at \(R=\Theta(d^2/\log d)\). For comparison, any such single-block anticommuting construction has \(\lfloor(m-1)/2\rfloor\le\log_2 N\). Pair the generators and take the commuting involutions \(\mathrm iJ_{2j-1}J_{2j}\) on the complexified space. The generator \(J_{2j-1}\) flips precisely the \(j\)-th eigenvalue, so all \(2^{\lfloor(m-1)/2\rfloor}\) sign patterns have equal nonzero multiplicity.

At \(N=8\), put \(X=\left(\begin{smallmatrix}0&1\\1&0\end{smallmatrix}\right)\) and use
\[
 IIJ,\ IJX,\ XJZ,\ ZJZ,\ JIZ,\ JXX,\ JZX
\]
as tensor products of three binary matrices. Each is skew-symmetric and orthogonal. Any two words have an odd number of positions containing distinct nonidentity factors, so they anticommute. This gives \(m=8\) and the saturating point \(d=64,\ R=512,\ p=1/8,\ F=1\).

At \(d=4\), one can take as the two Bell-space amplitudes \((\id-S_{\rm sw})/2\) and \(S_{\rm sw}/2\), where \(S_{\rm sw}|ab\rangle=|ba\rangle\). Each has rank one in its own cut and unit norm. This gives \(R=4,F=1,p=1/4\) after the isometry. Appendix~\ref{app:diagonal} gives a separate finite construction attaining \(R=32,F=1,p=1/8\) at \(d=16\). The latter exactly meets \eqref{eq:pf} and reaches a budget smaller than \(d^2/4\).

\subsection{Fixed path visibility}

Let \(\nu\in[0,1]\) multiply the off-diagonal path terms before the projection. Let \((P_{\rm inc},G_{\rm inc})\) and \((P_{\rm coh},G_{\rm coh})\) be the pairs \((p,pF)\) at \(\nu=0\) and \(1\) for the same protocol. The pair at \(\nu\) is their convex combination. For any allowed preparation, \eqref{eq:flat} gives \(G_{\rm inc}\le sP_{\rm inc}\) and \(G_{\rm coh}\le2sP_{\rm inc}\). Since \(P_{\rm coh}\ge G_{\rm coh}\), we obtain
\begin{equation}
 F_\nu\le f_\nu(s):=\frac{s(1+\nu)}{1-\nu+2\nu s}.
 \label{eq:visibility}
\end{equation}
For \(s<F_0\) it follows that a conditional fidelity \(F_\nu\ge F_0>0\) requires
\begin{equation}
 1-\nu\le\frac{2s(1-F_0)}{F_0(1-2s)+s} .
 \label{eq:noise}
\end{equation}
In particular at \(R=d^{\sqrt2+o(1)}\) and fixed \(F_0\) the permitted visibility defect is \(O(R/d^2)\). The equal-weight saturating family at \(s=1/m\) gives \(p_\nu=(1-\nu)/2+\nu/m\) and equality in \eqref{eq:visibility}.

For completeness, the upper boundary of \((p,G)=(p,pF)\) has two pieces at every saturating budget \(s=1/m\le1/2\). For \(c=\nu(1-2s)\) and \(\eta=s(1-\nu)/(1+c)\) it is
\begin{equation}
 G\le \min\{p f_\nu(s),\,\eta p+s-\eta\}.
 \label{eq:visibility-curve}
\end{equation}
To see the second bound, stack each route's successful amplitudes into a vector with norms \(a,b\), where \(a+b\le1\). Projection onto the copy of \(Y\) in each record captures squared fractions \(e_i\le s\). Target and orthogonal parts separately obey Cauchy--Schwarz, giving
\[
\begin{split}
G-\eta p\le {}&
a^2(e_+-\eta)+b^2(e_--\eta)\\
&+2\nu ab\big[(1-\eta)\sqrt{e_+e_-}+\eta\sqrt{(1-e_+)(1-e_-)}\big].
\end{split}
\]
Apply geometric--arithmetic mean to the two square roots. The bracket is at most \(s+\eta(1-2s)\) because \(0\le\eta\le1/2\) and \(e_i\le s\). The identity \(s-\eta=\nu[s+\eta(1-2s)]\) bounds the right-hand side by \((a+b)^2(s-\eta)\). The first bound in \eqref{eq:visibility-curve} is \eqref{eq:visibility}. To attain the second piece take the same two saturating path states with coefficients \(a,b\ge0\), \(a+b=1\), implemented with preparation and projection weights \(a,b\). Writing \(x=a^2+b^2\), we have \(p=x-c(1-x)\) and \(G=s[x+\nu(1-x)]\). As \(x\) varies over \([1/2,1]\), these give the segment from \(p=(1-c)/2\) to \(1\). For smaller \(p\), uniform thinning of the successful records gives the first piece.

\section{Tests and extensions for erasure resources}
\label{sec:erasure}

\subsection{Two-setting certification}

For an additive code \(C\subset G^k\), let \(P_Z\) check that the output in the computational basis belongs to \(C\). Let \(P_X\) check that the output in the local Fourier bases belongs to the annihilator \(C^\perp\). Equivalently \(P_X\) averages the joint translations by \(C\). These projections commute, and their common range is spanned by \(|C|^{-1/2}\sum_{c\in C}|c\rangle\). The two passing probabilities give
\begin{equation}
 F\ge \tr(P_Z\rho)+\tr(P_X\rho)-1 .
 \label{eq:two-settings}
\end{equation}
Compare this lower bound directly to \eqref{eq:finite-f} or \eqref{eq:visibility}. For the test against \eqref{eq:pf}, multiply the fidelity lower bound by the observed success probability. For the four-party AME target, the largest squared Schmidt coefficient over all nontrivial cuts is \(1/d\). A mixed state whose pure components each have Schmidt rank at most \(k_0\) in some nontrivial cut has \(F\le k_0/d\). The same two measurements thus also give an entanglement-dimension witness.

Table~\ref{tab:masks} gives two product-Pauli settings for \(Y_4\) in \eqref{eq:graph-ame}. Encode each physical-qubit eigenvalue \(\pm1\) as \(0,1\) and list the bits in station order. In each setting the passing strings satisfy four mod-two inner products with the masks. The passing projections have rank 16, commute, and intersect in the line of \(Y_4\). These identities follow by the binary sums in Appendix~\ref{app:pauli}.

\begin{table}[t]
\centering
\begin{tabular}{@{}ll@{}}
\toprule
Local settings in station order & Binary parity masks\\
\midrule
\(XX,ZY,ZY,ZY\) & \texttt{00010110, 00101111, 01001010, 10001101}\\
\(ZY,XX,YZ,YZ\) & \texttt{00010101, 00101110, 01001001, 10001111}\\
\bottomrule
\end{tabular}
\caption{Two product-Pauli settings and parity masks for \(Y_4\). Each setting passes exactly the strings orthogonal to its four masks.}
\label{tab:masks}
\end{table}

In the \(d=4,\ R=4\) construction each passing projection maps each unnormalized route component to \(Y_4/2\). Hence both passing probabilities equal \(F_\nu=(1+\nu)/(4-2\nu)\), with \(p_\nu=(2-\nu)/4\). Equation~\eqref{eq:two-settings} exceeds the classical-routing limit \(1/4\) when \(\nu>2/3\). It is larger than \(3/4\) when \(\nu>10/11\), which certifies all four levels across every nontrivial cut under the stated Schmidt-rank witness.

The tensor powers of the same two settings also apply to the saturation construction in \eqref{eq:projection-identity}. Pulled back through the isometry of Section~\ref{sec:saturation}, the two passing projections have orthonormal bases
\[
 N^{-1}\sum_{a,b}|a,b,a+t,b\rangle,\qquad
 N^{-1}\sum_{a,b}|a,b,a,b+t\rangle,\qquad t\in\FF_2^n,
\]
respectively. These identities can be evaluated on the binary isometry and then tensored. For \(t\ne0\), the first projection reads entries of \(P,P^\Gamma\) that change only the first label. These entries are zero because any off-diagonal block is skew-symmetric. The second projection changes only the second label within a diagonal block, which is a scalar identity. Thus both passing probabilities equal \(f_\nu(1/m)\). In the \(d=64,\ m=8\) example, the two-setting lower bound exceeds the stabilizer-support limit \(1/2\) for \(\nu>10/11\).

For the code in \eqref{eq:ame}, taking \(A\) as the sender's reference gives the isometry
\[
 |a\rangle\ \longmapsto\ d^{-1/2}\sum_{b\in\FF_q^n}|b,a+b,a+\lambda b\rangle .
\]
Erasing any one share leaves its joint state with \(A\) maximally mixed before decoding. The Schmidt basis on the two surviving shares can be mapped by a joint decoder to logical and auxiliary registers, with the auxiliary register entangled with the erased share and independent of the logical input. Bell measurement at the sender transmits an external input into this code. Logical addition by \(a_0\) shifts both \(C,D\) by \(a_0\), and logical phase can be read from the linear combination \(c-b=a\). The Weyl corrections can therefore be applied by the receiving stations individually.

\subsection{A six-terminal protocol with two independent inputs}

Two senders hold resource ports \(C,D\) and the receiving shares are \(A,E,B,F\). For \(d\ge3\) a prime power and \(\lambda\in\FF_d\setminus\{0,1\}\), consider
\begin{equation}
 |a,b\rangle\ \longmapsto\ d^{-1/2}\sum_{t\in\FF_d}
 |a+t,\ a+\lambda t,\ b+t,\ b+\lambda t\rangle_{AEBF}.
 \label{eq:two-input-code}
\end{equation}
Its normalized Choi state \(Y_{\mathrm{enc}}\) uses \((a,b)\) as the values on \(C,D\). The two inputs may be mutually entangled and entangled with a reference. If one share in \(A,E\) is erased, the two shares \(B,F\) recover \(b,t\). The surviving first-group share then determines \(a\). As \(t\) varies uniformly, the lost coordinate \(a+ct\), with \(c\in\{1,\lambda\}\), is a reversible reindexing of the auxiliary sum. In the recovered state this index labels a Bell auxiliary pair and is independent of \(a,b\). The argument for a lost share in \(B,F\) exchanges the roles. The code meets the quantum Singleton bound \cite{klapp} for one erasure with four shares and two inputs.

Use the same two raw routes at \(A,B,C,D\). Supply the three fixed Bell pairs \(AB,AE,BF\) as an independent tensor factor in both route components at the path projection. Count them separately from the raw link budget. All subsequent processing is LOCC among individual stations. Given \(\Phi_{AC}\Phi_{BD}\) at the four raw ports, the fixed \(AB\) pair provides \(t\). The sites \(A,B\) implement the two reversible linear maps in \eqref{eq:two-input-code}, and the \(AE,BF\) pairs transmit the new shares by deterministic teleportation \cite{bennett}. The same four-port bounds apply as follows.

\begin{proposition}[Two-input resource exponents]\label{prop:six}
With the three fixed Bell pairs supplied and counted separately, the region \eqref{eq:circle} and the finite bound \eqref{eq:finite-f} hold for \(Y_{\mathrm{enc}}\). The success bound is \(pF\le \max_i R_i/d^2\), and \eqref{eq:visibility} holds for the same visibility model. If the fixed \(AB\) pair is counted in the route crossing it, the optimal exponent of \(\max(R_+,dR_-)\) is \((1+\sqrt7)/2\).
\end{proposition}

\begin{proof}
For achievability use shifted crossing \cite[\emph{Shifted crossing}]{geo} with equal outer exponents and shift \(a_+^2-2\) for a point with \(a_\pm>0\) on the circle. At index \(N\) the two outer Bell dimensions each have log dimension \(N+o(N)\) in base two. Choose the least index \(N(d)\) for which both dimensions are at least \(d\). Then \(N(d)=(1+o(1))\log_2 d\). Project both ends of each Bell line to its first \(d\) labels and normalize the resulting target. These local maps preserve the rank upper bounds. This gives the raw Bell product \(\Phi_{AC}\Phi_{BD}\) at every allowed \(d\), and a single route gives the axis endpoints. Encode as above after the successful path projection. For the converse place \(A,E\) at \(u\), \(B,F\) at \(v\), \(C\) at \(-u\), and \(D\) at \(-v\). Invert the linear maps at the two coincident pairs of sites for pricing. This changes the target to the shared-label product \(\Phi_{AC}\Phi_{BD}\Phi_{AB}\), up to trivial legs. The three fixed Bell pairs have joint price \(\|u-v\|\log_2 d\) and the target has price \(4\log_2 d\) above it. The route prices in excess of the fixed-pair price are bounded by \eqref{eq:route-euclidean-cost}. The shared-label correlation theorem of \cite{arith} now gives the same converse including arbitrary successful product maps, since the fidelity also stays unchanged under the two colocated inverses.

Across the enlarged route cuts \(AEBF\mid CD\) and \(AED\mid BFC\), the normalized target has flat ranks \(d^2\) and \(d^3\), respectively. For the latter cut both sides can recover \((a,b,t)\), and for the former the receiving side determines them while the sender side reads only \((a,b)\). The supplied pairs multiply the route ranks by \(1\) and \(d\). The resulting Schmidt fractions are \(R_i/d^2\) for both routes, so the arguments of Section~\ref{sec:heralding} prove the probability and visibility bounds. Counting the \(AB\) pair minimizes \(\max(a_+,1+a_-)\) subject to \eqref{eq:circle}, leading to \(b^2+(b-1)^2=4\) and the stated root.
\end{proof}

For even \(d=2^n\ge4\), use \((\id-S_{\rm sw})/2\) and \(S_{\rm sw}/2\) on a binary factor and the identity Bell product on the other factor. At \(R=d^2/4\), \(F=1,\ p=1/4\) attains the bound and the same visibility curve \eqref{eq:visibility}. In the two-setting test on \(Y_{\rm enc}\), the setting on the internal code coordinate \(t\) is always satisfied. The two tests reduce on the unencoded ports to equality checks on \(AC,BD\) in the corresponding basis. In each test the two route components pass into orthogonal vectors of equal squared norm \(1/2\). For the computational basis they are the unequal and equal binary label parts of \(\id/2\). The simultaneous binary Fourier transform on all four ports leaves both components invariant. Thus each test passes with probability \(1/(2-\nu)\) and \eqref{eq:two-settings} yields \(F_\nu\ge\nu/(2-\nu)\).

The two-input resource also gives a cut-by-cut comparison. For every nontrivial cut its Schmidt spectrum is flat. Single and double cuts have ranks \(d,d^2\). Of the ten balanced cuts, the rank is \(d\) on \(AEC\mid BFD\) and \(d^3\) on the other nine. If \(k_{\mathrm L},k_{\mathrm R}\) are the ranks of the label map restricted to either side, the Schmidt rank is \(d^{k_{\mathrm L}+k_{\mathrm R}-3}\). Swapping \(C,D\) in the input Bell product is a rank-one route and reproduces all target cut spectra except the two balanced cuts interchanged by that swap. A constant raw input reproduces the rank \(d\) cut, and the raw product \(\Phi_{AB}\Phi_{CD}\) reproduces the other rank \(d^3\) cut, both using a rank-one route and the same encoding operations.

\subsection{Several senders and erasures}

Fix \(m\ge2\), \(1\le r<m\), and a prime power \(d\) with \(d-1\ge m(r+1)\). Each sender \(j\) has \(r+1\) receiving shares. Choose mutually distinct nonzero field points \(x_{jk}\), with \(0\le k\le r\) and \(1\le j\le m\). Supply \(r\) independent coherent shared labels \(t_1,\ldots,t_r\) across the receiving groups and fixed Bell pairs to deliver shares within each group. These resources are independent of the raw route state and enter both components as the same tensor factor at the path projection. Encode by
\begin{equation}
 |a_1,\ldots,a_m\rangle\ \longmapsto\
 d^{-r/2}\sum_{\mathbf t\in\FF_d^r}\bigotimes_{j=1}^m\bigotimes_{k=0}^r
 \left|a_j+\sum_{b=1}^{r}x_{jk}^{\,b}t_b\right\rangle .
 \label{eq:multi-code}
\end{equation}
With at most \(r\) erasures some group is intact and its Vandermonde system reads \(\mathbf t\). A share remains in every other group and determines its \(a_j\). Given the inputs, the \(s_0\le r\) lost coordinates have a rank-\(s_0\) coefficient matrix in the first \(s_0\) coordinates of \(\mathbf t\), by the distinct nonzero \(x_{jk}\). One can reindex the auxiliary state by the lost values together with \(r-s_0\) extra coordinates, so it is independent of the input. Erasing any entire group loses that group's input. The logical Weyl corrections act as joint shifts within each group and phases computed from the constant coefficient in its inverse Vandermonde transform. Equation~\eqref{eq:two-settings} applies to the linearly encoded Choi state.

Allow the \(2^{m-1}\) sign-pattern routes that place the two endpoints of each raw Bell line in opposite groups. Route budgets count one Schmidt dimension \(R\) across the corresponding raw cut and are symmetric. With the specified fixed resources and station-local postprocessing, the exponent at any fixed positive conditional fidelity is \(\sqrt m\). To prove the lower bound, colocate the receiving shares of group \(j\) at \(v_j\) and the sender's port at \(-v_j\), with the \(v_j\) orthonormal. Local inverses put the target into independent shared labels. The auxiliary labels contribute the same additive price \(r\Delta(\{v_j\})\log_2 d\) to the target and to the upper bound for each route. The raw contribution to the target price is \(2m\log_2 d\). For a sign pattern \(\sigma\), pulling the two group centers apart by distances \(\ell\) along \(\sum_j\sigma_j v_j/\sqrt m\) has price derivative \(2(\log_d R-\sqrt m)\log_2 d\) at \(\ell=0\). Below the threshold every route has a common positive price deficit proportional to \(\log d\). Summation over \(2^{m-1}\) terms costs a constant at fixed \(m\). The shared-label correlation theorem on the \(m\)-flat gives power-law decay of fidelity in \(d\).

For the reverse inequality, successively join a new raw Bell line to the crossing decomposition on the previous \(k\) lines. Pad the connecting lines of the existing terms with zeros to a common dimension \(d^{\sqrt k+o(1)}\). Apply zero-shift crossing with outer exponents \(\sqrt k,1\) to the connecting line and the new Bell line of dimension \(d\). Choose an index \((1+o(1))\log_2 d\) so that both produced outer dimensions cover the required dimensions, as in the two-line case. Project both ends of each line to its required dimension and contract the internal line's two outer legs into the group tensors. The new rank exponent is \(\sqrt{k+1}\), and the two terms correspond to the two placements of the new endpoints. Fixing the side of the first line's receiving endpoint makes these choices enumerate the \(2^{m-1}\) routes exactly once. The number of recursion steps is fixed as \(d\) grows (cf.\ \cite{sra}). A normalized path projection then gives an exact raw Bell product with positive probability, and deterministic coding gives \eqref{eq:multi-code}. The target across any extended route has flat Schmidt rank equal to \(d^m\) times the fixed auxiliary rank. The supplied resources multiply the route rank by the same auxiliary factor, so \eqref{eq:flat} and Cauchy--Schwarz give \(pF\le R/d^m\).

\section{Discussion}

The circle concerns a link dimension at fixed conditional fidelity. Its origin is the same squared geometry on the two sides of the proof. The two unit displacements add or subtract when a group is moved, and the CAT(0) midpoint redistributes those squared loads on the perimeter to supply a decomposition. The probability bound comes from the fraction of the target's flat Schmidt modes covered by a route. Critical heralding requires the same two low-rank routes to cancel all orthogonal amplitudes while collecting essentially that full fraction. The principal-angle formulation in Appendix~\ref{app:angles} makes this additional condition quantitative.

The model allows independently programmed route states. In spontaneous pair-source models the same source edge can appear in several perfect matchings, so different route amplitudes can depend on the same physical parameters \cite{krenn,pullagurla}. There the unrestricted four-qutrit AME fidelity and the six-photon qutrit GHZ brightness near unit fidelity pose distinct optimization problems. Related work on computational-basis and conjugate-basis correlations \cite{toth,liu,gong} supplies measurement tools for our setting, in which the fidelity threshold certifies the coherent preparation architecture rather than just the entanglement of the output.

\paragraph{Provenance.}
The human contributor directed the investigation and specified the physical operating task and the distinction between conditional and heralded performance. OpenAI Codex developed the arguments, produced the manuscript, and ran the finite computational checks. The asymptotic results rely on the cited tensor-spectral theorems and the proofs given here. The finite checks concern selected constructions and operator identities. The repository record specifies the level of human verification.

\appendix
\section{Boundary-flux proof of the code overlap bound}
\label{app:flux}

We use the probe lemma (\emph{Testing an upper bound by wires}) and the small absolute-error case of \emph{Boundary flux} from \cite{arith}. The latter applies at scale \(N\) to signed tensors whose support projects bijectively onto a specified set of incoming boundary legs in each generic direction. The total external bit count must be \(O(N)\), and a uniform price upper bound for an approximation with coefficientwise error \(2^{-\omega(N)}\) must be at least the ideal incoming flux minus \(o(N)\). A uniform bound is one valid at all nonexpansive images of a fixed finite set of terminal sites. Planar modular spectra satisfy the existence hypothesis for that lemma \cite{arith}. Here the four-terminal tile and its check are both two-in, two-out, so bijectivity survives independently relabeling every leg. We give the details of this extension to a code tile.

Write \(Y_0\) for the unnormalized code indicator with each station alphabet \(G\) of size \(d\), identifying \(G\) with its character group by a nondegenerate pairing. Suppose \(\|Z-Y_0\|_2\le\|Y_0\|_2/10\) and put \(L=Y_0-Z\). We first show
\begin{equation}
 \Pm(Z)\ge w_C-8 .
 \label{eq:close-price}
\end{equation}
Otherwise, use the probe lemma to adjoin a finite product \(W\) of auxiliary binary wires so that \(Z\otimes W\) has uniform bound \(w_C+w(W)-8-\gamma\) for some \(\gamma>0\) on the original sites, the origin, and the probe sites. The origin star gives \(L\otimes W\) the uniform bound \(w_C+w(W)\) since all four station vectors have norm one. These two bounds hold under translations and rescalings of the terminal set, with costs scaled by the linear factor.

Use an abstract integer lattice with one basis vector \(e_x\) for each distinct site in the enlarged tile and the linear placement \(\pi(e_x)=x\). For \(o\in[k]^b\), where \(b\) is the number of these sites, place a tile \(Y_0\otimes W\) at \(o\), with its leg at \(x\) placed at \(\pi(o+e_x)\). At every lattice point \(y\) reached by at least one primary code leg, place a check for the dual additive code \(C^\perp\), whose corresponding legs connect to the tile centers \(y-e_x\) when present. Unconnected check legs are external legs. Use equality checks for the probe wires. All legs of a given check are colocated. The dual code also projects bijectively onto every pair of coordinates. Indeed, the annihilator size is \(d^2\), and a dual codeword vanishing on one pair must vanish on the complementary pair because the original code projects onto all values there.

Take \(t=k^3\) independent parallel copies of this box, set \(N=tk^{b-1}\), and divide the placement by \(k\). In a generic direction \(g\), each primary tile takes as input the two legs at the largest projections. Its check takes as input the complementary two legs. All the supplying tiles of a check have higher center projections than all its receiving tiles. For each probe use the higher-projection end as a tile input. Thus every assignment to the incoming external legs extends uniquely by sweeping in decreasing center projection, with the checks evaluated after their inputs and before their outputs. The external leg count in bits is \(O(N)\). Every tile and check can independently receive signed permutations on its legs. The permutations preserve the unique sweep, and the ideal boundary now has entries \(0,\pm1\).

To compute the flux, start with all the incoming check ports and subtract the incoming check ports attached to a present tile. The first contribution is linear in the direction because each check always takes the same number of inputs, colocated. The second contribution per primary tile, up to linear functions of the direction, is \((\log_2 d)/k\) times the sum of its two largest station projections. Its integral is \(w_C/k\) by the Gaussian cut formula. Each probe supplies its wire length in the same normalization. The resulting flux is \(N(w_C+w(W))\). The number of input words in every chamber is \(2^B\) for some \(B=O(N)\). It is independent of the direction because a primary check takes two inputs and each present primary tile supplies two of them, with the analogous count of one for each probe check.

Expand \(Y_0=Z+L\) in the tiles, leaving \(W\) unchanged. Independently randomize each leg of each local tensor by a uniform signed permutation and use the same maps for every term of the expansion. On any fixed sweep, a local matrix \(V\) from inputs to outputs satisfies
\[
 \mathbb E\,\widetilde V^\dagger \widetilde V
   =\frac{\|V\|_2^2}{D_{\rm in}}\,\id .
\]
Here \(D_{\rm in}\) counts its input words, and signed input permutations give the scalar diagonal. The ratio is one for every ideal tile and check since a single completion exists per input. Independence and iteration along the sweep bound the root mean square Frobenius norm of an expanded term with \(j\) copies of \(L\) by \(2^{B/2}(1.1)^{M-j}(0.1)^j\), with \(M=tk^b=kN\). For the sum of terms with \(j>M/2\), the triangle inequality in mean square and the binomial theorem give the bound
\[
 2^{B/2}\sum_{j>M/2}\binom{M}{j}(1.1)^{M-j}(0.1)^j
 \le 2^{B/2}(1.3/\sqrt2)^M .
\]
Thus some choice of relabelings makes the discarded error \(2^{-\omega(N)}\) in Frobenius norm and hence componentwise.

For the remaining terms, fix the number \(j_o\) of replacements at each center \(o\) and sum the choices of the replaced copies among its \(t\) parallel tiles before contracting the checks. The probes factor out because their relabelings are fixed. For each center form the direct sum of its \(\binom{t}{j_o}\) primary tensors and map each site's blocks to its common output space. The sum costs at most the largest summand price plus that of a common label of dimension \(\binom{t}{j_o}\) on the four primary sites. A star at the image of the center bounds the latter cost by \(4t/k\). Attach the fixed probes once to the sum. Each summand with its probes has the same uniform upper bound \([t(w_C+w(W))-(t-j_o)(8+\gamma)]/k\). Since \(\sum_o(t-j_o)\ge M/2\), the selectors and tile bounds together cost at most \(N(w_C+w(W)-\gamma/2)\) for each retained count vector.

The internal checks cost zero. Move the external legs to a sufficiently fine fixed mesh before summing over the count vectors. Their total dimension in bits is \(O(N)\), so the move costs at most \(\gamma N/8\) and changes the flux by at most \(\gamma N/8\). Keep the original incoming leg sets, and group legs only when they go to the same mesh point and have the same incoming status in every original directional chamber. There are a fixed number of such groups. Grouping preserves the dimension in bits, the support bijections, and the approximation error. The at most \((t+1)^{k^b}\) count vectors cost \(O(k^b\log(t+1))=o(N)\) to sum on the fixed mesh, by a star or a spanning tree. These bounds hold on nonexpansive images because the maps extend to the internal sites by the nonexpansive extension property into the complete CAT(0) spectral spaces used in the boundary-flux argument \cite{geo,arith}. The resulting uniform price is below the ideal flux by \(\Omega(N)\), a contradiction. This proves \eqref{eq:close-price}.

For an arbitrary \(X\) with \(F_X>0\), tensor to \(j\) copies and take random station-local signed or phased permutations from joint code translations and annihilator phases on \(C^j\). The phase average zeros the coefficients outside the code and the translation average makes the remaining coefficients constant. Their joint average is the orthogonal projection onto the code vector. Rescale \(X^{\otimes j}\) so the expectation is \(Y_0^{\otimes j}\). The squared norm of a sample is \(F_X^{-j}\|Y_0^{\otimes j}\|_2^2\). Averaging \(\lceil100F_X^{-j}\rceil\) independent samples yields some result \(Z\) within relative Frobenius distance \(1/10\) by the variance bound. Each sample has price at most \(j\Pm(X)\), and their sum adds at most \(\Delta\log_2\lceil100F_X^{-j}\rceil\). Apply \eqref{eq:close-price} to the power code, which still has the same two-leg bijectivity, then divide by \(j\) and send \(j\) to infinity. This gives \eqref{eq:code-overlap}.

\section{Projection geometry at critical heralding}
\label{app:angles}

Given a rank-\(R_+\) support projection on \(AB\) and rank-\(R_-\) support projection on \(AD\), let \(P,Q\) denote their extensions to the whole space. Ranks less than the prescribed budgets are allowed. For \(A_\lambda=\lambda P+(1-\lambda)Q\) one has
\begin{equation}
 p_{\max}=\sup_{\substack{P,Q,\ 0\le\lambda\le1\\Y\in\ran A_\lambda}}
     \frac{1}{\langle Y,A_\lambda^+Y\rangle},
 \label{eq:inverse}
\end{equation}
where \(A_\lambda^+\) is the Moore--Penrose inverse. Indeed \((\|X_+\|_2+\|X_-\|_2)^2=\inf_\lambda(\|X_+\|_2^2/\lambda+\|X_-\|_2^2/(1-\lambda))\), with the usual endpoint convention. For fixed supports and \(\lambda\), the minimum on decompositions is the squared minimum norm of a preimage of \(Y\) under \((u,v)\mapsto\sqrt\lambda\,u+\sqrt{1-\lambda}\,v\), with \(u\in\ran P,v\in\ran Q\). This squared norm is \(\langle Y,A_\lambda^+Y\rangle\).

The expectation of \(A_\lambda\) on \(Y\) is \((\lambda\rank P_{AB}+(1-\lambda)\rank Q_{AD})/d^2\). Cauchy--Schwarz for the inverse shows equality at \(s=R/d^2<1\), if both supports are used, only when they have rank \(R\) and \(A_\lambda Y=sY\). The vectors \((P-s)Y,(Q-s)Y\) have equal nonzero norms, hence \(\lambda=1/2\). Conversely \((P+Q)Y=2sY\) for equal-rank supports suffices for saturation.

Write \(b=2-\sqrt2\), \(A=(P+Q)/2\). Using \(\lambda=1/2\) loses at most a factor of two, since \(A\succeq A_\lambda/2\) and the corresponding inverses compare on their support. At \(R\le d^{\sqrt2+o(1)}\), the measure \(\mu_Y\) of \(A\) in state \(Y\) has \(\int x\,d\mu_Y\le d^{-b+o(1)}\). A critical protocol attaining probability \(d^{-b+o(1)}\) would also have \(\mu_Y(0)=0\) and \(\int x^{-1}\,d\mu_Y\le d^{b+o(1)}\) for its feasible supports. Markov bounds for these two moments imply, for each fixed \(\epsilon>0\),
\[
 \mu_Y([d^{-b-\epsilon},d^{-b+\epsilon}])\ \ge\ 1-d^{-\epsilon+o(1)}.
\]
A principal angle \(\theta\in(0,\pi/2)\) contributes eigenvalues \((1\pm\cos\theta)/2\) to the average of two projections. Thus almost all the target weight would lie on difference directions of angle \(d^{-b/2+o(1)}\) at exponent scale. Since \(P,Q\) both act as identity on \(C\), this requires \((1-o(1))d\) such directions on \(ABD\), whose target reduced density matrix is a rank-\(d\) projection divided by \(d\). The inverse moment quantifies the remaining effect of smaller angles.

For exact saturation and \(0<s<1/2\) one also has \(\tr_B P_{AB}=\tr_D Q_{AD}=sd\,\id_A\). In fact the reduction to \(A\) of \((P+Q)YY^\dagger=2sYY^\dagger\) first gives the sum of these identities. Taking the reduction to \(A\) of the two equal matrices \((P-s)YY^\dagger(P-s)\) and \((Q-s)YY^\dagger(Q-s)\) gives the difference after multiplication by the nonzero factor \(1-2s\). It follows that on \(ABD\) the mean of the eigenvalues of \(PQP\) on \(\ran P\) is \(s\). The principal cosine required on the target difference directions at saturation is \(1-2s\), so the fraction of these principal directions is at most \(s/(1-2s)^2\). If the principal angles are all the same, then \(s=(1-2s)^2\) and hence \(s=1/4\) in this interval.

\paragraph{A one-cut formulation for arbitrary amplitudes.}
For the \(\FF_4^n\) representation, write \(t\in\FF_4\setminus\{0,1\}\) and let \(x^{[2]}\) denote componentwise squaring. The relabeling
\[
 S:(a,b,c,e)\longmapsto (t a^{[2]},\,e^{[2]},\,t^2 c^{[2]},\,b^{[2]})
\]
is an involution on basis states, exchanges the two cuts, and fixes \(Y\). On a codeword its first two outputs are \(a_1=t a^{[2]}, b_1=a^{[2]}+t^2 b^{[2]}\), and the last two are \(a_1+b_1,a_1+t b_1\). For an exact complex decomposition \(Y=X_++X_-\), let \(X=\operatorname{Re}(X_++SX_-)/2\). Then \((I+S)X=Y\), \(\SR_{\rtplus}(X)\le4R\), and \(2\|X\|_2\le\|X_+\|_2+\|X_-\|_2\). Conversely such an \(X\) provides the two routes \(X,SX\), with an equal-weight projection and probability \(1/(4\|X\|_2^2)\). Thus the one-cut variational problem changes the required rank by at most a factor four and retains the full critical exponent problem. For the normalized first route \(\psi=X/\|X\|_2\), the path projection extracts exactly the \(S\)-even part, which is along \(Y\). Its squared norm is \(p=|\langle Y,\psi\rangle|^2\), and \(\langle\psi,S\psi\rangle=2p-1\).

\section{Stabilizer support and tensor-product projectors}
\label{app:stabilizer}

\begin{proposition}\label{prop:stabilizer}
Suppose a successful pure record has amplitude \(X_++X_-\), and its two route components in that record lie in qubit Pauli stabilizer code subspaces with projections \(P,Q\), respectively. The projections may act on overlapping subsystems. For any normalized pure qubit stabilizer target \(Y\),
\[
 F\le 2(\langle Y,PY\rangle+\langle Y,QY\rangle).
\]
For a stabilizer AME with these code supports on \(AB,AD\) the bound becomes \(\min\{1,2(R_++R_-)/d^2\}\). It holds for mixtures whose components have the indicated stabilizer supports.
\end{proposition}

\begin{proof}
Let \(\mathcal S,\mathcal T\) be the stabilizer groups defining \(P,Q\), and let \(r\) be the binary rank of their commutation pairing. Let \(Q_0\) be the projection from the subgroup of \(\mathcal T\) commuting with all of \(\mathcal S\). Sandwiching the group average for \(Q\) with \(P\) gives \(PQP=2^{-r}PQ_0\), where \(PQ_0\) is a projection. For \(r=0\) the projections commute. For \(r\ge2\) all nontrivial principal cosines are at most \(1/2\), so the projection \(\Pi\) onto \(\ran P+\ran Q\) satisfies \(\Pi\preceq 2(P+Q)\).

For \(r=1\), define \(P_0\) from the subgroup of \(\mathcal S\) commuting with \(\mathcal T\). In the common \(P_0Q_0\) sector, \(P=(I+g)/2,Q=(I+h)/2\) for anticommuting Pauli observables \(g,h\). Here \(\Pi=I\). Restricting \(Y\) to this sector gives zero or a scalar multiple of another pure stabilizer state. The expectations of \(g,h\) in that state are in \(\{0,\pm1\}\), at most one nonzero, so the expectation of \(P+Q\) is at least \(1/2\). On the complementary central sectors at most one of \(P,Q\) is nonzero, and \(\Pi=P+Q\) there. Thus \(\langle Y,\Pi Y\rangle\le2\langle Y,(P+Q)Y\rangle\) in all cases. The target fidelity of every unit vector in the sum of the supports is bounded by \(\langle Y,\Pi Y\rangle\). The AME reductions give \(\langle P\rangle=R_+/d^2,\ \langle Q\rangle=R_-/d^2\).
\end{proof}

For \(Y_4^{\otimes n}\) and power-of-two \(R\) with \(4\le R\le d^2/4\), this gives an exact optimum \(F=\min(1,4R/d^2)\) within stabilizer supports, and the largest \(p\) at this fidelity is \(1/4\). The two four-dimensional components of Section~\ref{sec:saturation} are stabilizer states because their raw binary parts are products of Bell states and the embedding consists of Clifford gates and appended stabilizer ancillas. Tensor both routes with the same normalized uniform linear subcode of size \(R/4\) on the remaining copies. It has rank \(R/4\) in every balanced cut by the two-leg code bijectivity, and squared overlap \((R/4)/16^{n-1}\) with the remaining target. Thus the construction saturates both the stabilizer fidelity bound and \eqref{eq:pf}. At \(R=d^2/2\), projection onto the two outcomes of one local Pauli splits \(Y\) into components of rank \(R\), with \(F=1,p=1/2\). The case \(R=d^2\) uses one route. The same argument leading to \eqref{eq:visibility}, with \(P_{\rm coh}\ge G_{\rm coh}/f_*\) for \(f_*=\min(1,4s)\), gives the sharp stabilizer-support bound \(F_\nu\le s(1+\nu)/(1-\nu+2s\nu/f_*)\) at these budgets. The above protocols attain it, with a single route at \(R=d^2\).

Suppose the support in a successful record is obtained from a rank-\(R_i\) qubit stabilizer code by Clifford gates and \(t_i\) Pauli rotations on the cut subsystem. Move the Cliffords to the end, conjugating the rotation axes accordingly. The subgroup commuting with all the axes fixes every vector in the rotated support, up to the final Clifford conjugation. If \(r_i\) is the binary rank of the commutation matrix between the axes and the initial generators, this subgroup defines a containing stabilizer code of dimension \(2^{r_i}R_i\le 2^{t_i}R_i\). The smallest stabilizer code containing the support can have lower dimension. Thus at the critical budget a pure record of fixed positive fidelity requires \(r_i\ge(2-\sqrt2-o(1))\log_2 d\) on at least one route. For mixtures the same necessity applies to a record with fidelity at least the conditional fidelity. The support hypothesis applies to the recorded amplitudes after any local filters.

\paragraph{Whole blocks of the four-dimensional construction.}
Another restricted model retains entire blocks of the local rank-four support \(P_i^{(1)}\) or its rank-twelve complement at each of \(n\) copies. Denote a block by \(S\subset[n]\) for the copies in which the rank-four support occurs. Its rank fraction is \(w(S)=4^{-n}3^{n-|S|}\). Suppose \(\mathcal A_i\) are the blocks retained in route \(i\). For any \(J\subset[n]\), take the product of normalized \((I-P_+^{(1)})Y_4\) on \(J\) and normalized \((I-P_-^{(1)})Y_4\) on \(J^c\). It overlaps \(Y_4^{\otimes n}\). If there is no \(S\in\mathcal A_+\) avoiding \(J\) and no \(S\in\mathcal A_-\) avoiding \(J^c\), both supports kill this vector, precluding exact preparation. For \(J\) uniform of size \(j=\lfloor n/2\rfloor\), the probability that \(S\) avoids \(J\), divided by its rank fraction, is
\[
 \frac{\binom{n-|S|}{j}}{\binom{n}{j}}\,4^n3^{|S|-n}.
\]
Its maximum is \(O(2^{n/2})\) by the adjacent ratio \(3(n-j-|S|)/(n-|S|)\) and Stirling's formula at \(|S|=n/4+O(1)\). The same estimate holds for \(J^c\). A union bound then requires \(R=\Omega(d^{7/4})\).

For upward-closed block families, the necessary avoidance condition is equivalent to requiring every \(S\) to be in \(\mathcal A_+\) or its complement in \(\mathcal A_-\). To see sufficiency, write \(\chi_++\chi_-=Y_4\) for the two unit-norm components and expand the tensor power. The product indexed by \(S\) uses \(\chi_+\) on \(S\) and \(\chi_-\) on \(S^c\). Since \(P_+^{(1)}\chi_+=\chi_+\), its plus-route block projections can be nonzero only on supersets of \(S\). The same argument for the minus route uses \(S^c\). One family must contain at least half the blocks. The least rank fraction of any half of the blocks comes from the largest cardinalities, since \(w(S)\) decreases with cardinality. Its exponent follows from the upper tail at \(n/2\) of a binomial distribution with parameter \(1/4\). Choose the majority families and, for even \(n\), cover each tied \(S\) by admitting \(S\) to \(\mathcal A_+\) or \(S^c\) to \(\mathcal A_-\). This attains the rank exponent \(2+\log_4(\sqrt3/2)\).

For odd \(n\), consider the one-copy space spanned by \(\chi_+,\chi_-\). Saturation gives \(P_i^{(1)}Y_4=\chi_i/2\), so this space reduces both local projections. Within it the plus range and its orthogonal complement are spanned by \(\chi_+\) and \(\chi_-+\chi_+/2\), respectively, with the reverse choice for the minus projection. Thus in the \(n\)-fold power of this space, the plus majority range is spanned by the products indexed by \(|S|>n/2\). Each projected block basis vector is a linear combination of products indexed by supersets of that block, and the two families have the same number of basis vectors. The minus range is spanned by the products indexed by \(|S|<n/2\). This gives uniqueness of the two components in this space. The two Gram eigenvalues per copy are \(1/2,3/2\). For the majority indicator \(f(S)=\mathbf1_{|S|>n/2}\), the first route's norm squared is \(\sum_T3^{|T|}|\widehat f(T)|^2\), with normalized Walsh coefficients. The highest-order coefficient has magnitude \(2^{-n}\binom{n-1}{(n-1)/2}\), so the norm squared is between \(\Omega(3^n/n)\) and \(3^n/2\). Projection onto the tensor power of the reducing space preserves both block supports and can only improve the norm sum. Thus for odd \(n\) these majority supports have optimal probability \(3^{-n+o(n)}\).

\section{Code-coordinate constructions and restrictions}
\label{app:diagonal}

\subsection{Two compatible diagonal bases}

Take \(d=4^n\) with \(n\) even, \(G=\FF_4^n\), and \(t\in\FF_4\setminus\{0,1\}\). Set \(V=G^2\) and use the absolute trace pairing on \(V\). In the first cut label rows by \((a,b)\) and columns by \((a',b')\) through \((c,e)=(a'+b',a'+tb')\). In the second cut relabel rows as \((a,(e-a)/t)\) and columns as \((c-b,b)\). The target is \(\id/d\) in both cuts. Under the reshuffling \(\Theta\) from the first matrix to the second, the old row-column pair \((y+u,y)\) becomes \((y+(M+L)u,y+Mu)\), where
\[
 L=\begin{pmatrix}1&1\\t^{-1}&1\end{pmatrix},\qquad
 M=\begin{pmatrix}0&1\\0&1\end{pmatrix}.
\]
For the translation and phase operators \(X^u|y\rangle=|y+u\rangle\) and \(Z^v|y\rangle=(-1)^{\langle v,y\rangle}|y\rangle\), this yields
\begin{equation}
 \Theta(X^uZ^v)=(-1)^{\langle v,Mu\rangle}X^{Lu}Z^v .
 \label{eq:theta}
\end{equation}

Divide the \(n\) field components into equal halves \(E,F\), using the same split on each coordinate of \(V\). Let \(S_0\) exchange the halves of \(G\) and let \(H=\left(\begin{smallmatrix}0&S_0\\S_0&0\end{smallmatrix}\right)\). A phase correction \((-1)^{\phi(u)}\), with \(\phi(u)=\langle Hu_F,u_E\rangle\), makes \(X^uZ^{Hu}\) a representation of the additive group \(V\). Indeed the polarization of \(\phi\) equals the product phase \(\langle Hu,u'\rangle\). Its trace vanishes for every nonidentity label, so its common diagonal basis contains every character exactly once. For \(X^{Lu}Z^{Hu}\) the corresponding phase is \(\phi'(u)=\langle H u_F,L u_E\rangle\), since \(L^\mathsf{T}H=HL\) is alternating under the trace pairing. Equation~\eqref{eq:theta} then gives the Fourier multiplier \((-1)^{q(u)}\), \(q=\phi+\phi'+\langle Hu,Mu\rangle\), between their two eigenvalue representations. The polarization matrix
\[
 H+L^\mathsf{T}H+HM+M^\mathsf{T}H
 =\begin{pmatrix}S_0/t&S_0\\S_0&S_0\end{pmatrix}
\]
is nondegenerate. Also \(q\) vanishes on either half, so choosing dual coordinates makes \(q\) the hyperbolic quadratic form with \(\kappa=\log_2 d\) pairs. Computing its Walsh transform gives the convolution kernel
\begin{equation}
 (\mathcal H g)(x)=d^{-1}\sum_y(-1)^{Q(x+y)}g(y),
 \qquad
 Q(x)=\sum_{j=1}^{\kappa} x_jx_{\kappa+j},\quad
 x,y\in\FF_2^{2\kappa}.
 \label{eq:quadratic-hadamard}
\end{equation}
This transform obeys \(\mathcal H^2=I\) and \(\mathcal H\mathbf1=\mathbf1\). For the two routes in these bases, exact preparation is \(f+\mathcal H g=\mathbf1\), where \(f,g\) are the diagonal entries of the scaled matrices \(dX_+,dX_-\). Their ranks are the two support sizes and \(p=d^2/(\|f\|_2+\|g\|_2)^2\).

\subsection{An exact construction at local dimension 16}

For \(Q_3\) on six bits, pair the low and high three bits. Let \(C_0=\{0,9,19,30,39,44,53,58\}\) be a set of labels in this binary convention. For any distinct \(x,y\in C_0\) one has \(Q_3(x+y)=1\). Thus \(\langle\mathbf1_{C_0},\mathcal H_3\mathbf1_{C_0}\rangle=-6\). The constant part has norm squared 1 and the orthogonal part has norm squared 7. The involution \(\mathcal H_3\) is \(+1\) on the constant part and hence \(-1\) on the latter part. Take \(A=C_0\times\FF_2^2\) using one unconstrained hyperbolic pair in dimension eight. Then \(|A|=32\) and \((I+\mathcal H)\mathbf1_A=\mathbf1/4\). The choice \(f=g=4\mathbf1_A\) gives ranks 32, component norms \(\sqrt2\), and \(F=1,\ p=1/8\). Construction in the two actual cuts uses the corresponding character projectors. Their scaled matrix identities are specified in Appendix~\ref{app:pauli}. At the same \(R\), the stabilizer-support limit of Proposition~\ref{prop:stabilizer} is \(F\le1/2\) and the classical-routing limit is \(F\le1/8\).

\subsection{What diagonal support saturation imposes}

For the two diagonal bases, exact saturation with common budget \(R<d^2\) requires \(f,g\) to be \(d^2/(2R)\) times indicator functions of two equal-size sets \(A,B\), by \eqref{eq:inverse}. Hence \(\mathbf1_A+\mathcal H\mathbf1_B=2R/d^2\). Multiplying by \(d(-1)^{Q(x)}\) gives
\[
 d(-1)^{Q(x)}\mathbf1_A(x)
 =\frac{2R}{d}(-1)^{Q(x)}
 -\sum_{y\in B}(-1)^{Q(y)}(-1)^{Q(x+y)+Q(x)+Q(y)}.
\]
Represent these functions by their unique multilinear polynomials in the binary \(x_j\). Every degree-\(j\) coefficient of the character sum is divisible by \(2^j\), since each character is a product of factors \(1-2x_l\). Every coefficient of the left side is divisible by \(d\). The coefficient of \(\prod_{j=1}^{\kappa/2}x_jx_{\kappa+j}\) in the middle term is \((2R/d)(-2)^{\kappa/2}\), which must be divisible by \(d\). Therefore \(2^{3\kappa/2-1}\mid R\). In particular these diagonal projections can saturate the exact finite-\(d\) probability only for \(R\ge d^{3/2}/2\). Likewise, if all amplitudes of \(f,g\) belong to \(\eta\mathbb Z\), the same comparison with the divided identity gives \(1/\eta\in 2^{-\kappa/2}\mathbb Z\). Since \(\sum_x(f(x)+g(x))=d^2\), the normalized integer coefficients must then have maximum magnitude at least \(d^{3/2}/(2R)\).

For unrestricted diagonal weights one can take \(f=g=h=\operatorname{Re}(f+g)/2\), at the cost of doubling the support budget while increasing or preserving \(p\). Set \(\mu=2h/d^2\). The exact condition and the probability become
\[
 \sum_x\mu(x)=1,\qquad
 \widehat\mu(\xi)=0\quad(\xi\ne0,\ Q(\xi)=0),\qquad
 p=\frac{1}{d^2\|\mu\|_2^2}.
\]
Thus in this submodel the critical matching construction asks for a signed measure with support at most \(d^{\sqrt2+o(1)}\) and squared norm at most \(d^{-\sqrt2+o(1)}\). The coefficient divisibility bounds above apply to exact equality or to a common coefficient grid.

\subsection{Rank-one affine-coset blocks}

In the original matrix coordinates of \eqref{eq:theta}, let \(W\le V\) be binary linear. Suppose \(P\) projects to a single equal-modulus vector on each coset of \(W\) and let \(s=1/|W|\). If \(\Theta(P)+Q=2sI\) for a projection \(Q\) on the second cut, then \(Q\) has one equal-modulus vector on each \(LW\) coset, by the support and diagonal. Let \(\alpha,\beta:V\to\CC\) be their unit-modulus phase functions. For \(u\in W\), the off-diagonal cancellation and diagonal condition together read
\begin{equation}
 \alpha(y+u)\overline{\alpha(y)}
 \overline{\beta(y+(M+L)u)}\beta(y+Mu)
   =(-1)^{\mathbf1_{u\ne0}} .
 \label{eq:difference}
\end{equation}
Choose four increments in \((y,u)\) such that each increment fixes the argument of the corresponding factor on the left. The fourfold multiplicative difference is one. If the four \(u\) increments are independent, evaluation at \(u=0\) gives a right side of \((-1)^{15}=-1\). Thus \(|W|\le8\).

In fact, assume the two route matrices are block diagonal on the cosets of \(W\) and \(LW\), respectively, with every block of rank at most one and with arbitrary complex entries within the blocks. Exact preparation in this model requires \(\max_i R_i=\Omega(d^2)\). The two scaled matrices evaluated at corresponding entries can be written
\[
 a(y,u)=\alpha(y+u)\gamma(y),\qquad
 b(y,u)=\beta(y+(M+L)u)\delta(y+Mu),\qquad
 a(y,u)+b(y,u)=\mathbf1_{u=0}
\]
for \(u\in W\). At least one of the nonzero diagonal sets \(T_a,T_b\) has density at least \(1/2\) in \(V\). The finite abelian corners theorem \cite{mandache} has the following consequence for any density \(\rho>0\). For a set \(T\) of density at least \(\rho\) and linear maps \(C_1,C_2:W\to V\), if \(\dim W\) is large enough, some \(w\) outside a prescribed subspace of dimension at most three makes \(T\cap(T-C_1w)\cap(T-C_2w)\) have density bounded below in terms of \(\rho\). To see this, choose a fixed-dimensional subspace \(U\) disjoint from the prescribed subspace, large enough for the corners theorem at density \(\rho/2\). For uniform \(z\in V\), the set of \((s,t)\in U^2\) satisfying \(z+C_1s+C_2t\in T\) has mean density at least \(\rho\). For a fraction at least \(\rho/2\) of the \(z\) it contains a corner. Fix the most frequent \((s,t,w)\) and translate \(z\). This yields a bound of \(\rho/(2|U|^3)\).

Take \(D_i=I,0,M+L,M\) in succession and increments \((D_iw_i,w_i)\). Starting from \(T_a\), choose four independent \(w_i\) by applying the density conclusion to the two maps \(D_i,D_i+I\) at step \(i\). The intersection makes \(a\) nonzero throughout the resulting binary four-cube based at \((y,0)\). If starting from \(T_b\) use \(D_i+M+L,D_i+M\) instead and obtain the same property for \(b\). On this cube the product of \(a\) over even vertices equals the product over odd vertices, because each factor's argument is invariant along one increment. The analogous identity holds for \(b\). The fifteen vertices off \(u=0\) satisfy \(a=-b\) with both nonzero. Substituting into the two parity-product identities gives \(a=-b\) also at the base, contrary to its diagonal value. This bounds \(\dim W\) by an absolute constant. One matrix has at least \(d^2/2\) nonzero diagonal elements and each block contains at most \(|W|\) of them. Its rank is therefore \(\Omega(d^2)\).

\section{Finite algebraic certificates}
\label{app:pauli}

\paragraph{Pauli checks at \(d=4\).}
Use the unnormalized row matrices for \(Z,X,Y\)
\[
 I_2,\qquad
 \begin{pmatrix}1&1\\1&-1\end{pmatrix},\qquad
 \begin{pmatrix}1&-\mathrm i\\1&\mathrm i\end{pmatrix},
\]
respectively. Let \(B_s\) be the rows of the tensor product for setting \(s\) selected by Table~\ref{tab:masks}. The integer coefficient array \(T=16Y_4\) is given by the phase in \eqref{eq:graph-ame}. Array \(T_+\) (respectively \(T_-\)) is obtained by reading the four diagonal incidence labels on the unnormalized two-leg Hadamard transform at \(C,D\) of \(I-S_{\rm sw}\) (respectively \(S_{\rm sw}\)), then multiplying by the perimeter phase. In these coordinates \(T=T_++T_-\). Direct summation over the eight bits gives
\[
 2 B_sT_\pm=B_s T,\qquad
 (B_1^\dagger B_1)(B_2^\dagger B_2)
 =(B_2^\dagger B_2)(B_1^\dagger B_1)=4TT^{\mathsf T}.
\]
For an explicit check, enumerate the 256 eight-bit strings in increasing order. For each string form the twelve incidences by the rule in \eqref{eq:graph-ame}, construct \(T,T_\pm\) as just specified, and construct the rows by indexing the tensor products with the strings selected by the four parity tests. In each setting the selected rows coincide with the support of the transformed \(T\), and have norm squared \(32\). The matrix identity gives \(P_1P_2=|Y_4\rangle\langle Y_4|\) for \(P_s=B_s^\dagger B_s/32\). The route equations give \(P_sT_\pm=T/2\).

The two axes on each bit in the table are different. Rotate them to \(Z,X\) by a one-qubit Clifford and relabel signs. The resulting state has support of size 16 on an affine binary subspace in each of the two conjugate bases. Equality in the Fourier support bound \(16\cdot16\ge256\) forces all terms in a nonzero Fourier coefficient to align, and all computational magnitudes on the support to agree. Thus the state is a constant indicator times a character, which local translations and phases turn into an additive code indicator. Its two-station projections are bijective by the AME condition. On two bits per station such a code is equivalent by local linear transformations to \eqref{eq:ame} over \(\FF_4\). First relabel to make the third coordinate \(a+b\), then the fourth \(a+Tb\), with \(T,T+I\) invertible on \(\FF_2^2\). Such a matrix \(T\) has minimal polynomial \(z^2+z+1\), so it is multiplication by \(t\) in suitable coordinates.

\paragraph{Integer projectors at \(d=16\).}
Choose field basis \(1,t\) with \(t^2=t+1\) in each \(\FF_4\) coordinate. Use \(E\) for the first \(\FF_4\) coordinate of both \(a,b\), and \(F\) for the second. For \(u_E\) use its binary coordinates in the ordered basis of the two bits of \(b_E\) followed by those of \(a_E\). Use the coordinate vector of the functional \(e\mapsto q(e+u_F)\) for the other half. Let \(k(u)\in\FF_2^8\) be this eight-bit coordinate vector. For the set \(A\) in Appendix~\ref{app:diagonal}, enumerate the 256 translations \(u\) and form the integer matrices
\[
 D_+=\sum_u w(u)(-1)^{\phi(u)}X^u Z^{Hu},\qquad
 D_-=\sum_u w(u)(-1)^{\phi'(u)}X^{Lu} Z^{Hu},
 \qquad
 w(u)=\sum_{x\in A}(-1)^{k(u)\cdot x}.
\]
Then \(D_i^{\mathsf T}=D_i,\ D_i^2=256D_i,\ \tr D_i=32\cdot256\), and \(\Theta(D_+)+D_-=64I\). These identities also follow by character orthogonality and the evaluation of \((I+\mathcal H)\mathbf1_A\). Integer evaluation checks them directly using the original four-index permutation for \(\Theta\). In the first and second cuts the components of the normalized target are \(4D_+/(256d)\) and \(4D_-/(256d)\), respectively. Their squared norms are both 2 and their sum gives the normalized AME.

\end{document}